\newcommand*{\ContributorName}{Shuaipu Cheng}
\newcommand*{\ContributorEmail}{2025202010032@whu.edu.cn}
\newcommand*{\ContributorAffiliation}{Wuhan University}
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headsep=7mm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
  pdfauthor={\ContributorName},
  pdftitle={Mixed norms of bilinear exponential sums in short hyperbolic windows}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\Om}{\Omega}
\newcommand{\ve}{\varepsilon}
\newcommand{\dist}[1]{\lVert #1\rVert_{\T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\filename}[1]{\texttt{#1}}

\allowdisplaybreaks[1]
\title[Mixed norms in hyperbolic windows]{Mixed norms of bilinear exponential sums\\ in short hyperbolic windows}
\ifx\ContributorName\empty\else
  \author{\ContributorName}
  \ifx\ContributorAffiliation\empty\else\address{\ContributorAffiliation}\fi
  \ifx\ContributorEmail\empty\else\email{\ContributorEmail}\fi
\fi
\date{}
\begin{document}
\begin{abstract}
We determine, up to absolute factors, the norm on $\ell^p\times\ell^r$ of
the form with entries $\exp(2\pi i\alpha ab)$ supported on
$A<a\le 2A$ and $x<ab\le x+H$, for $X\le x\le 2X$ and $1\le H\le X$.
Put $U=\lceil AH/X\rceil$, $V=\lceil H/A\rceil$, and let $L$ be the
minimum of $U$, $V$ and $q+UV\|q\alpha\|_{\mathbb R/\mathbb Z}$ over
positive integers $q$. Uniformly for $1\le p,r\le\infty$, the
norm is comparable to its value at frequency zero times $L^{-\min(1-1/p,\,1-1/r,\,1/2)}$.
The proof combines maximal large-sieve sampling
with a lower bound for arbitrary subsets of a rectangle and a
decomposition of the window into matchings. For bounded coefficients, a value at least $\eta H$ forces
$q+(H^2/X)\|q\alpha\|_{\mathbb R/\mathbb Z}\ll\eta^{-2}$ for some
positive integer $q$ whenever both local side lengths exceed a
sufficiently large multiple of $\eta^{-2}$ and $H\ge 2A$. We give
examples forcing both scales simultaneously.
\end{abstract}
\maketitle

\section{The norm and the window}\label{sec:intro}

Write $e(y)=\exp(2\pi i y)$ and $\dist y=\min_{z\in\Z}|y-z|$.
Bilinear sums with phase $e(\alpha ab)$ occur when a convolution is
restricted to a short interval. A basic question is how much
cancellation the phase forces even when both coefficient sequences
can be chosen freely. For a short product interval, one row sees
only a fraction of the available columns. This changes the scale
at which a rational approximation to $\alpha$ affects the sum.

Let $A,X,x,H$ be positive integers with $X\le x\le 2X$ and
$1\le H\le X$. Define
\[
 \Om=\{(a,b)\in\Z_{>0}^2:A<a\le 2A,\ x<ab\le x+H\},\qquad N=|\Om|.
\]
In particular $b\le\lfloor 3X/A\rfloor$. For a finite set $E$ of
integer pairs and $1\le p,r\le\infty$, put
\begin{equation}\label{eq:norm}
 S_E(u,v;\alpha)=\sum_{(a,b)\in E}u_av_b e(\alpha ab),\qquad
 \B_{p,r}(E;\alpha)=
 \sup_{\norm{u}_p,\norm{v}_r\le1}|S_E(u,v;\alpha)|.
\end{equation}
The two norms use counting measure and the coefficients are complex.
The supremum is attained since only finitely many coordinates matter.
The norm of the empty form is zero. We use $1/\infty=0$ and set
\[
 s=1-1/p,\qquad t=1-1/r,\qquad
 \lambda=\min(s,t,1/2),\qquad \gamma=\max(s+t-1,0).
\]

For positive integer side lengths $m,n$ define the quantity
\begin{equation}\label{eq:L}
 L_{m,n}(\alpha)=
 \min\big\{m,n,\ \min_{q\in\Z_{\ge1}} (q+mn\dist{q\alpha})\big\}.
\end{equation}
Only $q\le\min(m,n)$ can affect this minimum. The side lengths
that enter our result are
\begin{equation}\label{eq:windows}
 Z=X/H,\qquad U=\lceil A/Z\rceil,\qquad V=\lceil H/A\rceil,\qquad
 L=L_{U,V}(\alpha).
\end{equation}
Throughout, the comparison constants in $\ll$ and $\asymp$ are
absolute, including at the endpoints of the exponent ranges.

\begin{theorem}\label{th:main}
For every real $\alpha$ and every $1\le p,r\le\infty$,
\begin{equation}\label{eq:relative}
 \B_{p,r}(\Om;\alpha)\asymp L^{-\lambda}\B_{p,r}(\Om;0).
\end{equation}
When $AH/X\ge1$ and $H/A\ge2$ this takes the explicit form
\begin{equation}\label{eq:mixed}
 \B_{p,r}(\Om;\alpha)\asymp
     Z^\gamma U^s V^t L^{-\lambda}.
\end{equation}
\end{theorem}

Proposition~\ref{prop:thin} gives a degree formula for the remaining
cases. With both weights bounded by one we have
\begin{equation}\label{eq:bounded}
 \B_{\infty,\infty}(\Om;\alpha)\asymp N/\sqrt L
\end{equation}
even when $N$ is small. In the range of \eqref{eq:mixed}, the
$\ell^2$ operator norm is comparable to $\sqrt{UV/L}$. The factor
$Z^\gamma$ describes the difference between concentrating the two
weights in one box and using many boxes along the hyperbola.
The exponent $\lambda$ is already present in a single
rectangle.

\begin{corollary}\label{cor:inv}
There is an absolute $C\ge 4$ with the following property.
Suppose $Y\ge1$, $\min(A,X/A)>CY^{22}$ and
$\norm{u}_\infty,\norm{v}_\infty\le1$. If
$|S_\Om(u,v;\alpha)|\ge X/Y^{11}$, there is a positive integer $q$ with
\begin{equation}\label{eq:inverse}
 q\le C(H/X)^2Y^{22},\qquad
 \dist{q\alpha}\le C Y^{22}/X .
\end{equation}
\end{corollary}

The power $11$ in this normalization comes from a specific Type~II
inverse problem \cite{lean}. Section~\ref{sec:inverse} gives the
result for a general threshold and shows that one family of inputs
forces both scales in \eqref{eq:inverse}. The lower bounds allow the
weights to depend on the frequency. They give no lower bound for a
prescribed arithmetic sequence.

\subsection*{Context}
For a product interval inside an $m$ by $n$ rectangle, Tao
\cite[Theorem~14(ii)]{tao} considers the threshold
$\tau\sqrt{mn}\norm u_2\norm v_2$. His elementary argument gives
$q\ll\tau^{-2}$ and $\dist{q\alpha}\ll\tau^{-4}/(mn)$ outside the
case $\min(m,n)\ll\tau^{-4}$. The maximal large sieve gives the
power $2$ in all three places, as recorded in
Corollary~\ref{cor:tao}. We use the classical maximal inequality of
Montgomery \cite[Theorem~2]{mont} in the form of
\cite[Theorem~19.18]{mv}. Related applications with moving endpoints
appear in \cite[proof of Lemma~2.2]{mrt} and
\cite[Sections 5.4 and 6]{robles}. The general polynomial-phase Type~II
inverse theorem of Matom\"aki, Shao, Tao and Ter\"av\"ainen
\cite[Theorem~4.2(iii)]{mstt} describes structure using a multiplicative
twist and variation on progressions. Here the linear phase permits
a two-sided norm estimate at each individual frequency.

The full $n$ by $n$ square with $\alpha=1/n$ gives the discrete
Fourier matrix. In that case $L_{n,n}=n$, so the rectangular estimate
below gives $n^{s+t-\lambda}$, in agreement with the exact norms
of Gilbert and Rzeszotnik \cite[Theorem~2.1]{gr} for the unitary
transform. Indeed our matrix is $\sqrt n$ times that transform up
to permutations, and the operator exponents are $r$ and $p'$,
where $1/p'=s$. Our argument treats arbitrary real frequencies and
the loss of entries caused by the product interval. The main point is that a lower bound survives both restrictions.
On each rectangle it costs only the density of the retained entries.
For the whole window a matching of boxes permits simultaneous choices
of the two weights, with random signs removing cross terms.

\section{A rectangle with missing entries}\label{sec:rect}

Let $E$ lie in the product of two intervals of $m$ and $n$ consecutive
integers. Write $\ell=L_{m,n}(\alpha)$ and $\rho=|E|/(mn)$.
Translating the intervals to $[1,m]$ and $[1,n]$ preserves
the norm in \eqref{eq:norm} because the linear and constant terms in
$\alpha(i+a_0)(j+b_0)$ can be absorbed into the weights.
Here and below intervals of indices consist of integers.

\begin{proposition}\label{prop:local}
For every such $E$,
\begin{equation}\label{eq:localbelow}
 \B_{p,r}(E;\alpha)\ \ge\
 \frac{\rho}{\sqrt{72}}\,m^s n^t\ell^{-\lambda}.
\end{equation}
If the sections along the longer side are intervals, possibly empty,
then
\begin{equation}\label{eq:localabove}
 \B_{p,r}(E;\alpha)\ \ll\ m^s n^t\ell^{-\lambda}.
\end{equation}
For equal side lengths it suffices to have the interval property in
one direction.
\end{proposition}

\subsection{Counting neighboring frequencies}
For the upper bound assume $m\le n$, interchanging the variables
and their exponents if necessary. Put $D=1/(8n)$ and
\[
 K=\max_{1\le i\le m}
 \#\{1\le c\le m:\dist{(c-i)\alpha}\le D\}.
\]
\begin{lemma}\label{lem:occ}
We have $K\le 9m/(4\ell)$.
\end{lemma}
\begin{proof}
The case $K=1$ follows from $\ell\le m$. Otherwise order the
$K$ integers at a maximizing center. Let $q$ be the shortest
consecutive gap and $w$ the difference of the extreme integers.
Then $(K-1)q\le w\le m$. Subtracting two relations to the center,
we obtain $z,z'\in\Z$ with
\[
 |q\alpha-z|\le 2D,\qquad |w\alpha-z'|\le 2D .
\]
The integer $wz-qz'$ has absolute value at most
$2D(w+q)\le4mD\le1/2$, so it vanishes. Consequently
\[
 (K-1)|q\alpha-z|\le (w/q)|q\alpha-z|
       = |w\alpha-z'|\le2D .
\]
Using $q$ in \eqref{eq:L} now gives
$(K-1)\ell\le m+2mnD=5m/4$. Adding $\ell\le m$ proves the claim.
\end{proof}

\subsection{Maximal sampling and interpolation}
For $D$-separated points $\xi_i$ on $\T=\R/\Z$, the maximal large
sieve \cite[Theorem~19.18]{mv} gives
\begin{equation}\label{eq:mls}
 \sum_i\max_{0\le k\le n}
 \left|\sum_{j=1}^k v_j e(j\xi_i)\right|^2
 \ll (n+D^{-1})\norm v_2^2 .
\end{equation}
The uniformity in the upper endpoint is useful because each row
can start and end at different columns.

Join distinct indices $i,c$ whenever $\dist{(i-c)\alpha}\le D$.
The maximum degree is at most $K-1$. Greedy coloring therefore splits
the indices into at most $K$ classes of separated frequencies, even
when some original samples coincide. Write $J_i$ for the interval of
columns allowed in row $i$. A sum on $J_i$ is a difference of two
prefix sums. Applying \eqref{eq:mls} to each class and then
Lemma~\ref{lem:occ} gives
\[
 \sum_{i=1}^m\left|\sum_{j\in J_i}v_j e(\alpha ij)\right|^2
 \ll Kn\norm v_2^2\ll(mn/\ell)\norm v_2^2 .
\]
Cauchy--Schwarz yields $\B_{2,2}\ll\sqrt{mn/\ell}$.

Regard the matrix as a linear map on the column vector. Its
$\ell^1\to\ell^\infty$ norm is at most one. Interpolate with the
preceding $\ell^2\to\ell^2$ bound by the Riesz--Thorin theorem at
parameter $2\lambda$. With $1/p_0=1-\lambda$ this gives
$\B_{p_0,p_0}\ll(mn/\ell)^\lambda$. Since $p,r\ge p_0$,
\[
 \norm u_{p_0}\le m^{s-\lambda}\norm u_p,\qquad
 \norm v_{p_0}\le n^{t-\lambda}\norm v_r.
\]
This proves \eqref{eq:localabove} with an absolute implied constant.

\begin{corollary}\label{cor:tao}
If $E$ has the interval property of Proposition~\ref{prop:local} and
$|S_E(u,v;\alpha)|>\tau\sqrt{mn}\norm u_2\norm v_2$ with $\tau>0$,
then either $\min(m,n)\ll\tau^{-2}$ or some positive integer $q$
satisfies $q+mn\dist{q\alpha}\ll\tau^{-2}$.
\end{corollary}
\begin{proof}
The $\ell^2$ estimate gives $\ell\ll\tau^{-2}$. Apply \eqref{eq:L}.
\end{proof}

\subsection{Coherent groups of rows}
We next prove the lower bound. In this part the order of $m,n$ is
arbitrary. There is a partition of the rows into $J\le6\ell$ nonempty
groups with
\begin{equation}\label{eq:coh}
 \dist{(i-i')\alpha}\le 1/(6n)
 \quad\text{whenever \(i,i'\) belong to the same group.}
\end{equation}
Indeed, if $\ell=m$, use singletons. If $\ell=n$, sort the
fractional parts of $i\alpha$ into $6n$ equal arcs. Otherwise write
$q\alpha=z+\theta$ with $z\in\Z$, $|\theta|=\dist{q\alpha}$ and
$\ell=q+mn|\theta|$. Divide $(0,m]$ into
\[
 P=\max(1,\lceil 6mn|\theta|/q\rceil)
\]
equal half-open intervals and group the rows of each interval by
residue modulo $q$. The number of groups is at most
$qP\le q+6mn|\theta|\le6\ell$. Within a group, $q$ divides $i-i'$
and $|i-i'|\le m/P$, proving \eqref{eq:coh}.

For a group $g$ and column $j$ let
\[
 w_{gj}=\sum_{\substack{i\in g\\(i,j)\in E}}e(\alpha ij),\qquad
 d_{gj}=\#\{i\in g:(i,j)\in E\}.
\]
The angle between any two summands is at most $\pi/3$ by
\eqref{eq:coh}. Projection onto the direction of one summand gives
$|w_{gj}|\ge d_{gj}/2$. The same inequality holds for an empty sum.

\subsection{Two choices of weights}
First let $\lambda=s$. Put $k_g=|g|$ and $e_g=\sum_j d_{gj}$.
On one group take the constant row weight $k_g^{-1/p}$, and zero
elsewhere. Use column weights of modulus $n^{-1/r}$ that align the
column sums. This gives
\[
 \B_{p,r}(E;\alpha)\ge
 \frac{1}{2n^{1/r}}\max_g\frac{e_g}{k_g^{1/p}}
 \ge\frac{|E|}{2n^{1/r}m^{1/p}J^s},
\]
since $\sum_g k_g^{1/p}\le m^{1/p}J^s$. This implies
\eqref{eq:localbelow} because $s\le1/2$. If $\lambda=t$, transpose
the argument, including the construction of the groups.

It remains to handle $\lambda=1/2$. Give each group an independent
uniform sign $\epsilon_g$. For a fixed column let
$Z_j=\sum_g\epsilon_g w_{gj}$ and $T_j=\sum_g|w_{gj}|^2$. Then
$\E|Z_j|^2=T_j$ and $\E|Z_j|^4\le3T_j^2$. In the fourth moment every
index must occur an even number of times, and the three pairings
each contribute at most $T_j^2$ in absolute value. H\"older gives
$T_j\le(\E|Z_j|)^{2/3}(\E|Z_j|^4)^{1/3}$. Thus, also when $T_j=0$,
\[
 \E|Z_j|\ge\sqrt{T_j/3}
 \ge\frac{\sum_g d_{gj}}{2\sqrt{3J}}
 \ge\frac{\sum_g d_{gj}}{\sqrt{72\ell}} .
\]
Sum over columns before choosing the signs. One realization gives
$\sum_j|Z_j|\ge |E|/\sqrt{72\ell}$. Using these signs as row
weights and aligning the columns attains this bound for
$p=r=\infty$. Scaling by $m^{-1/p}n^{-1/r}$ proves
\eqref{eq:localbelow} and completes Proposition~\ref{prop:local}.

\section{Putting the rectangles together}\label{sec:glue}

Let $1/h=\gamma$, with $h=\infty$ if $\gamma=0$. We use the
elementary diagonal norm identity below for finite nonnegative
sequences $(b_j)$.
\begin{equation}\label{eq:diag}
 \sup_{\norm a_p,\norm c_r\le1}\sum_j b_j|a_jc_j|=\norm b_h .
\end{equation}
If $1/p+1/r\ge1$, H\"older and monotonicity of sequence norms give
the upper bound, and a single coordinate gives equality. Otherwise
$1/p+1/r+1/h=1$. Equality in H\"older follows by taking
$|a_j|^p$ and $|c_j|^r$ proportional to $b_j^h$ for the finite
exponents, and using ones for any infinite exponent. The zero
sequence is immediate.

\begin{lemma}\label{lem:match}
Partition the rows and the columns into groups. Write $E_e$ for
the nonempty intersections of $E$ with the resulting boxes and
$b_e=\B_{p,r}(E_e;\alpha)$. Suppose the boxes can be colored with
$J$ colors so that boxes of the same color share neither a row group
nor a column group. Then
\[
 J^{-1}\norm{(b_e)}_h\le\B_{p,r}(E;\alpha)\le J\norm{(b_e)}_h .
\]
\end{lemma}

\begin{proof}
For a single color the norm of the restricted form is exactly
the $\ell^h$ norm of its block norms. Indeed \eqref{eq:diag} applies
to the norms of the restrictions of the two inputs. For the reverse
inequality choose local maximizing vectors, rotate each local value
to be nonnegative, and scale the vectors by the maximizing factors
in \eqref{eq:diag}. The global upper bound follows by adding the
colors.

To see why each color gives a lower bound for the full form, fix
maximizing vectors for this color, with all unused groups set to
zero. Assign each box of the color an independent uniform sign.
Multiply the row vector and the column vector of that box by the
same sign. Both input norms are unchanged. Products inside a chosen
box are unchanged, and every cross term has mean zero. Hence the
full norm dominates the chosen color's norm. The largest color norm
is at least $J^{-1}\norm{(b_e)}_h$ by the triangle inequality.
\end{proof}

\subsection{Geometry of the window}
Group consecutive rows in sets of size $U$ and consecutive columns
in sets of size $V$, padding the last groups with zeros. If
$(a,b),(a',b')\in\Om$ are in the same row group then
$|a-a'|\le U-1<AH/X$ and
\[
 a|b-b'|\le |ab-a'b'|+b'|a-a'|<H+(3X/A)(AH/X)=4H .
\]
The column span is less than $4V$, so a row group meets at most five column groups. If the points
are in the same column group then $|b-b'|<H/A$ and
\[
 b|a-a'|\le |ab-a'b'|+a'|b-b'|<H+2A(H/A)=3H .
\]
Since $b>X/(2A)$ the row span is less than $6AH/X$, and a column
group meets at most seven row groups. In particular each nonempty
box conflicts with at most $4+6=10$ others, so eleven colors suffice
by a greedy coloring. Both types of coordinate sections within a
box are intervals.

\begin{proof}[Proof of \eqref{eq:mixed}]
Assume $AH/X\ge1$ and $H/A\ge2$. Let $M$ be the number of nonempty
boxes. Then
\[
 M\le 5\lceil A/U\rceil\le10Z,\qquad
 H/Z\le UV\le4H/Z.
\]
For each $a$ the number of admissible columns equals
$\lfloor(x+H)/a\rfloor-\lfloor x/a\rfloor$. This is at least
$\lfloor H/a\rfloor\ge H/(2a)$, since $a\le2A\le H$. Hence
\begin{equation}\label{eq:N}
 H/4\le N\le H+A .
\end{equation}
The upper bound holds for every $H$. Writing $\rho_e=|E_e|/(UV)$
for the densities of the boxes gives
$\sum_e\rho_e=N/(UV)\ge Z/16$. Thus
\[
 \norm{(\rho_e)}_h\ge M^{1/h-1}\sum_e\rho_e\ge Z^\gamma/160,
 \qquad \norm{(1)_e}_h=M^{1/h}\le10Z^\gamma .
\]
Apply Proposition~\ref{prop:local} in each box, followed by
Lemma~\ref{lem:match}. This proves \eqref{eq:mixed} with constants
independent of both exponents. At $\alpha=0$ we have $L=1$, so
\eqref{eq:relative} follows in this range.
\end{proof}

The argument also retains an explicit lower bound valid for
\emph{every} window. For $p=r=\infty$ we have $h=1$ and summing the
local lower bounds gives
\begin{equation}\label{eq:explicitlow}
 \B_{\infty,\infty}(\Om;\alpha)\ge N/(11\sqrt{72L}).
\end{equation}

\subsection{Very short windows}
Write $c_b$ and $d_a$ for the number of points of $\Om$ in column
$b$ and row $a$, respectively. In the next formulas omit zero
degrees, including when the exponent is zero.

\begin{proposition}\label{prop:thin}
If $H/A<2$ then
$\B_{p,r}(\Om;\alpha)\asymp\norm{(c_b^s)_b}_h$.
If $AH/X<1$ then
$\B_{p,r}(\Om;\alpha)\asymp\norm{(d_a^t)_a}_h$.
Both estimates hold uniformly in $\alpha$.
\end{proposition}
\begin{proof}
In the first case each row contains at most two points. Split its
entries between two sets so each set has at most one entry in
each row. In one such set let $k_b$ be the positive column degrees.
The columns have disjoint supports in the row variable. The norm
of a single column is $k_b^s$ by duality, whatever the phases, so
the norm of this set is $\norm{(k_b^s)_b}_h$ by \eqref{eq:diag}.

Each restricted norm is bounded by the full norm. Indeed, for the
chosen set put the unused row coordinates equal to zero. Multiply
each column by an independent sign and each used row by the sign
of its unique chosen column. The unwanted entries vanish in
expectation. Coordinatewise, $c_b^s$ is bounded by the sum of the
two restricted powers, with missing columns contributing zero.
This proves the lower bound with factor $1/2$. The upper bound with
factor $2$ follows by the triangle inequality.

In the second case an active column has $b>X/(2A)$, so its row
interval has length at most $H/b<2AH/X<2$. Transpose the first
argument.
\end{proof}

In either case $1\le L\le2$, so Proposition~\ref{prop:thin} proves
\eqref{eq:relative} in the outstanding ranges. This completes
Theorem~\ref{th:main}.

\section{Inverse estimates and simultaneous sharpness}\label{sec:inverse}

\begin{proposition}\label{prop:eta}
Let $H\ge2A$ and suppose $\B_{\infty,\infty}(\Om;\alpha)\ge\eta H$
with $\eta>0$. There is an absolute $C_0$ such that either
$\min(U,V)\le C_0\eta^{-2}$ or some positive integer $q$ satisfies
\begin{equation}\label{eq:eta}
 q+(H^2/X)\dist{q\alpha}\le C_0\eta^{-2}.
\end{equation}
Conversely, if the left side of \eqref{eq:eta} is at most $R$ for
some $q$, then $\B_{\infty,\infty}(\Om;\alpha)\gg H/\sqrt R$.
\end{proposition}
\begin{proof}
By \eqref{eq:bounded} and \eqref{eq:N}, $L\le C_0\eta^{-2}$.
The first assertion follows from $UV\ge H^2/X$.
For the converse, $R\ge1$. If $AH/X<1$ then $L=1$. Otherwise
$UV\le4H^2/X$, so $L\le4R$. Apply \eqref{eq:explicitlow}
and \eqref{eq:N}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:inv}]
Take $C=\max(4,C_0)$ and write $\delta=H/X$. From
$X/Y^{11}\le N\le H+A$ and $A<X/(CY^{22})$ we get
$H\ge X/(2Y^{11})$. Thus $H/A\ge2$. Set $\eta=1/(\delta Y^{11})$.
Then
\[
 \min(U,V)\ge\delta\min(A,X/A)>C\delta Y^{22}
 \ge C_0\delta^2Y^{22}=C_0\eta^{-2}.
\]
Using \eqref{eq:eta} gives \eqref{eq:inverse}. In particular the
factor $\delta^2$ in the bound for $q$ cancels against $H^2/X$
when one bounds $\dist{q\alpha}$.
\end{proof}

\subsection{A family forcing both scales}
The following construction also satisfies the size conditions
$A\ge Y^{190}$, $A^3\le X$ and $2^{Y^{100}}\le X$ of \cite{lean}.
It gives a single obstruction to improving either bound, even if
one allows any fixed polynomial loss in the other.

\begin{proposition}\label{prop:sharp}
Let $Y$ tend to infinity through integers, and choose positive
integers $d=d(Y)$ with $d=o(Y^{11})$. There are inputs with
$H/X=\delta=1/d$ and weights bounded by one for which
$|S_\Om(u,v;\alpha)|\ge X/Y^{11}$ and the following holds.
For any fixed $B,M>0$, for all sufficiently large $Y$, every
$q\in\Z_{\ge1}$ and $z\in\Z$ satisfying
$q\le Y^B$ and $|q\alpha-z|\le Y^M/X$ also satisfy
\begin{equation}\label{eq:forced}
 q\ge \frac{\delta^2Y^{22}}{2\cdot10^6},\qquad
 |q\alpha-z|\ge \frac{Y^{22}}{2\cdot10^7 X}.
\end{equation}
\end{proposition}

\begin{proof}
Set
\[
 A=4Y^{190},\qquad X=2d A^3\,2^{Y^{100}},\qquad x=X,\qquad H=X/d
\]
and choose
\[
 Q=\left\lfloor\frac{\delta^2Y^{22}}{10^6}\right\rfloor,\qquad
 \beta=\frac{1}{10\delta^2 X},\qquad \alpha=1/Q+\beta.
\]
Since $\delta Y^{11}\to\infty$, eventually
$Q\ge\delta^2Y^{22}/(2\cdot10^6)\ge1$. The side conditions of
\eqref{eq:mixed} hold. In particular $UV\le4\delta^2 X$, so testing
the denominator $Q$ gives $L\le Q+UVQ\beta\le7Q/5$. Now
\[
 \B_{\infty,\infty}(\Om;\alpha)
 \ge\frac{H}{44\sqrt{72(7/5)Q}}\ge \frac X{Y^{11}}
\]
by \eqref{eq:explicitlow}, \eqref{eq:N}, and
$44^2\cdot72\cdot(7/5)<10^6$. Choose maximizing weights.

For the claimed range of $q,z$, we have
\[
 |q-Qz|\le Q\big(Y^M/X+q\beta\big)<1
\]
eventually, because $d,Q$ grow at most polynomially in $Y$ and
$X$ grows faster than every fixed power. Hence $q=Qz$, so
$q\ge Q$ and $|q\alpha-z|=q\beta\ge Q\beta$. Substitution of the lower bound on $Q$ gives
\eqref{eq:forced}.
\end{proof}

For $d=1$ both powers of $Y$ in \eqref{eq:inverse} are therefore
optimal. Taking, for instance, $d=Y$ also tests the power of $H/X$
in the denominator bound. Sharpness here concerns orders of
magnitude. The constants in the construction allow slack.

\section{An elementary estimate with explicit constants}\label{sec:lean}

We finish with an elementary variant suited to formal verification.
The loss relative to the sharp error in
\eqref{eq:inverse} depends logarithmically on $Y$ and is independent
of $X$. The argument also allows the window to move outside
$[X,3X]$.

For this section allow any nonnegative integers $x,H$ and retain
the explicit restriction $1\le b\le B=\lfloor3X/A\rfloor$. Denote
the restricted sum by $S$. Assume $|u_a|,|v_b|\le1$.
\begin{theorem}\label{th:dyad}
Suppose $R>0$, $k$ is a nonnegative integer, $2R\le A$,
$4RA^2<X$ and $R\le2^k$. If $|S|^2>12X^2/R$, then some positive
integer $q$ satisfies
\begin{equation}\label{eq:dyad}
 q\le2R,\qquad \dist{q\alpha}\le 2(2k+3)R/X .
\end{equation}
\end{theorem}
\begin{proof}
Write $I=(A,2A]\cap\Z$ and
$F(a,b)=\mathbf 1_{x<ab\le x+H}\,e(\alpha ab)$. Cauchy--Schwarz
in the column variable yields
\[
 |S|^2\le B\sum_{a,c\in I}G(a,c),\qquad
 G(a,c)=\left|\sum_{b=1}^B F(a,b)\overline{F(c,b)}\right|.
\]
As the common columns form an interval, the geometric sum bound
gives $G(a,c)\le B$ and $G(a,c)\le1/E$ whenever
$\dist{(a-c)\alpha}>E>0$.

Put $D=RA/X$, so $4AD<1$. If every row has at most $A/R$ indices
$c$ with $\dist{(a-c)\alpha}\le D$, including itself, then
\[
 |S|^2\le BA\big((A/R)B+A/D\big)\le12X^2/R.
\]
Thus some row has more than $A/R\ge2$ such indices. The shortest
consecutive gap in this set is at most $2R$ and gives a return
within $2D$ of an integer. Indeed, if the set has size $l>A/R$,
the gap is at most $A/(l-1)\le2R$. Choose the \emph{least} positive
$q$ with $\dist{q\alpha}\le2D$ and a nearest integer $z$ to $q\alpha$.

Fix any row $i$ and $0<E\le D$. Let $t(E)$ count indices
$c\ne i$ with $\dist{(c-i)\alpha}\le E$. If $t(E)>0$, restore $i$
and denote the span by $w$. Every gap is at least $q$ by minimality,
so $t(E)q\le w\le A$. For some $z'\in\Z$,
$|w\alpha-z'|\le2E$. Since $|wz-qz'|\le4AD<1$, we obtain
\[
 t(E)|q\alpha-z|\le2E .
\]
This holds at every scale with the same $q,z$, including trivially
when $t(E)=0$.

Suppose $|q\alpha-z|>2K_0/X$ where $K_0=(2k+3)R$.
Then $t(E)\le EX/K_0$. In row $i$, the diagonal contributes at
most $3X/A\le2X/R$, and the terms at distance greater than $D$
contribute at most $A/D=X/R$. A band $(E/2,E]$ contributes at most
$2t(E)/E\le2X/K_0$. Use the $k$ bands with $E=D/2^j$,
$0\le j<k$. Since $D/2^k\le A/X$, the remaining off-diagonal terms
contribute at most $(A/K_0)(3X/A)=3X/K_0$. Thus each row sums to
at most $4X/R$, contradicting $|S|^2>12X^2/R$.
\end{proof}

Taking $R=13Y^{22}$ in Theorem~\ref{th:dyad}, if $Y\ge1$,
$26Y^{22}\le A$, $52Y^{22}A^2<X$, and $|S|\ge X/Y^{11}$, we get
\begin{equation}\label{eq:leanpower}
 q\le26Y^{22},\qquad
 \dist{q\alpha}\le26(2k+3)Y^{22}/X
 \quad\text{for }k=\lceil\log_2(13Y^{22})\rceil .
\end{equation}
The strict inequality in the hypothesis follows from $12/13<1$.

\subsection*{Scope of the formal verification}
Local verification used Lean 4.36.0 and Mathlib revision
\href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{\texttt{fc4f59e577fe}}.
The following declarations are in the namespace
\texttt{Csp233Research}.
\begin{itemize}
\item In \filename{Main.lean}, \texttt{inverse\_dyadic} proves
Theorem~\ref{th:dyad} and \texttt{power\_dyadic} proves the estimate
in \eqref{eq:leanpower} for any natural $k$ with $13Y^{22}\le2^k$.
Both produce an integer $z$ in the distance bound.
\item In \filename{Sampling.lean}, \texttt{occupancy} proves the
bound of Lemma~\ref{lem:occ} on a translated row interval, for any
positive lower bound on the costs in \eqref{eq:L}.
The declaration \texttt{window\_spans} proves the two real-variable
span implications used in Section~\ref{sec:glue}.
\item In \filename{Obstruction.lean}, \texttt{det\_obstruction} and
\texttt{scale\_obstruction} verify the last arithmetic step of
Proposition~\ref{prop:sharp} under the explicit smallness condition
$Q(\ve+q\beta)<1$ for an error bound $\ve$.
\end{itemize}
The maximal large sieve, interpolation, the choice of weights,
the assembly of the boxes and the asymptotic construction are
paper arguments. The full mixed-norm and sharp inverse theorems are
therefore outside the machine-checked claims. The local axiom reports
for these declarations list only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The Lean source files and logs are not included in this version.

\subsection*{Methodology}
The starting point was the public Lean contribution \cite{lean}.
OpenAI Codex (GPT-6) was used for mathematical discovery, proof
development and checking, literature searches, drafting and editing
the manuscript, and preparing and running the Lean code.

\end{document}